\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.85in,centering,headsep=16pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{
  pdftitle={The second-order cost of exact sampling with input preview},
  pdfsubject={Working paper P38, version 2.0, December 28, 2026. Exact sampling, input preview and seed entropy},
  pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true
}
\allowdisplaybreaks[1]
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title[Exact sampling with input preview]%
  {The second-order cost of exact sampling with input preview}
\author{Kevin Cui}
\date{January 3, 2027}
\thanks{Revised from working paper P38, version 2.0 (December 28, 2026), archived at \href{https://github.com/nfz/math/tree/cb4f231/papers/exact-sampling-input-preview}{GitHub} (repository concept DOI \href{https://doi.org/10.5281/zenodo.25680005}{10.5281/zenodo.25680005}).}
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering
  \large\bfseries\@title\par\endgroup}
\g@addto@macro\@maketitle{\vskip-13pt}
\renewcommand{\@setauthors}{\begingroup\centering\small\normalfont\authors\par\endgroup}
\makeatother
\DeclareMathSizes{9}{10}{7}{5}
\begin{document}
\begin{abstract}
A sampler receives row indices from a fixed finite probability table.
One independent discrete seed must realize the product law for every
input word. Write \(h\) for the largest row entropy and \(a,b\) for the
least and greatest standard deviations of self-information among
the maximizing rows. With sequential announcements the minimum
seed entropy exceeds \(nh\) by
\((b-a)\sqrt{2n/\pi}+\kappa\ln n+O(1)\) bits. We express \(\kappa\)
in terms of the ranges of third central moments at the two variance
endpoints. It vanishes when \(a=0\). Full preview gives an excess
of \((b-a)\sqrt{n/(2\pi)}+O(1)\). Thus for \(a<b\) it halves the
square-root coefficient. When \(a=b>0\), the sequential excess grows
logarithmically exactly when the maximizing rows differ in their
third moments. Sublinear maximum lookahead preserves the sequential
square-root coefficient. For \(a<b\) we give strict intermediate
bounds for sliding windows of fixed fractional length in \((0,1)\).
The proof integrates optimized tails and uses discrete comparison
with a nonlinear heat equation. For rational tables a game without
feedback realizes the same excesses up to a bounded error after
accounting for uniform copy labels. Its optimal probability of
winning all rounds is one half when the action sets grow with \(n\)
as specified in the construction.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{Exact sampling with input preview}

\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\on}{\mathrm{seq}}
\newcommand{\pv}{\mathrm{full}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\M}{\mathcal M}
\newcommand{\T}{\mathcal T}

\section{Introduction}

Suppose two distributions each have entropy four bits. One assigns
mass \(1/8\) to each of four outcomes and \(1/32\) to each of sixteen
others. The second assigns mass \(1/4\) to each of two outcomes and
\(1/64\) to each of thirty-two others. A sampler must handle any
sequence of requests for these two distributions. For every fixed
sequence, the requested \(n\) independent draws have entropy \(4n\).
Yet a single source of randomness that serves every sequence needs
more entropy. At four rounds its minimum is \(16+19/16\) bits if
requests arrive one at a time, and \(16+9/8\) bits if all requests
arrive before the first draw. We will compute the leading term of
this difference for general finite tables.

\subsection{Information available to the sampler}
Let \(W=(W_i(y))\) be a fixed finite stochastic matrix.
The request at position \(j\) is a row index \(i_j\). A prescribed
schedule \(r=(r_1,\ldots,r_n)\), with \(1\le r_j\le j\), announces
\(i_j\) immediately before output \(r_j\). Indices announced at the
same time arrive together. The schedule is known in advance and
does not depend on the input or on the outputs. The sampler draws
a discrete seed \(Z\) before any announcement, independently of the
input. Thereafter it uses deterministic functions of the seed,
all announcements so far and previous outputs. We require
\begin{equation}\label{eq:law}
 \Pr\{Y_1=y_1,\ldots,Y_n=y_n\}
       =\prod_{j=1}^n W_{i_j}(y_j)
 \quad\text{for every fixed input word }(i_1,\ldots,i_n).
\end{equation}
Let \(C_n(r)\) be the minimum Shannon entropy of \(Z\), in bits.
There are finitely many deterministic response plans. Combining
seeds with the same plan can only decrease entropy. Independent
draws prepared for each row and time give a feasible finite seed,
so compactness and continuity yield the minimum.

For \(Y\) distributed according to row \(i\), write
\[
 I_i=-\log_2 W_i(Y),\qquad h_i=\E I_i,\qquad
 s_i^2=\Var(I_i).
\]
Only positive cells occur in \(I_i\). Define
\[
 h=\max_i h_i,\qquad \M=\{i:h_i=h\},\qquad
 a=\min_{i\in\M}s_i,\qquad b=\max_{i\in\M}s_i .
\]
Using one maximizing row throughout shows \(C_n(r)\ge nh\).

\begin{mainthm}
For any sequence of schedules with maximum lookahead
\(w_n=\max_j(j-r_j)=o(n)\),
\begin{equation}\label{eq:seq}
 C_n(r)=nh+(b-a)\sqrt{2n/\pi}+o(\sqrt n).
\end{equation}
This includes sequential announcements \(r_j=j\).
With full preview \(r_j=1\) for every \(j\),
\begin{equation}\label{eq:preview}
 C_n^{\pv}=nh+(b-a)\sqrt{n/(2\pi)}+o(\sqrt n).
\end{equation}
\end{mainthm}

When \(b>a\) the ratio of the two excesses over \(nh\) tends to
two. If \(a=b\), the expansions give a vanishing square-root
coefficient. Even in this case the finite costs can differ.
We next give the precision available for the two endpoint schedules.
Write \(\phi\) for the standard normal density. For \(s\in\{a,b\}\)
let
\[
 m_i=\E(I_i-h)^3\quad (i\in\M),\qquad
 \Delta_s=\max_{i\in\M:\,s_i=s}m_i-\min_{i\in\M:\,s_i=s}m_i .
\]

\begin{theorem}[Fixed-table remainders]\label{thm:bounded}
For each fixed finite table, in bits,
\begin{align}
 C_n^{\pv}&=nh+(b-a)\sqrt{n/(2\pi)}+O_W(1),\label{eq:boundedFull}\\
 C_n^{\on}&=nh+(b-a)\sqrt{2n/\pi}+\kappa\ln n+O_W(1),
 \label{eq:boundedSeq}\\
 \kappa&=
 \begin{cases}
 \displaystyle\frac{ab\phi(1)}{3(a+b)}
       \left(\frac{\Delta_a}{a^3}+\frac{\Delta_b}{b^3}\right),& a>0,\\[5pt]
 0,&a=0 .
 \end{cases}\notag
\end{align}
Here \(\ln\) denotes the natural logarithm. For \(a=b>0\) both
half-lines contribute, giving \(\kappa=\phi(1)\Delta_a/(3a^2)\).
\end{theorem}

\begin{corollary}\label{cor:bounded}
If \(a=b>0\), the excess \(C_n(r)-nh\) is bounded uniformly over
all horizons and prescribed schedules if and only if the maximizing
rows have the same third moment \(m_i\).
\end{corollary}
\begin{proof}
An earlier announcement can be stored and used at its original
time. Thus \(nh\le C_n(r)\le C_n^{\on}\), and the sequential
schedule itself belongs to the family.
\end{proof}

For a sliding window \(r_j=\max(1,j-w_n)\) with
\(w_n/n\to\alpha\in(0,1)\) and \(a<b\), Theorem~\ref{thm:window}
places the lower and upper limits of the normalized excess strictly between
the full and sequential coefficients. The companion paper
\cite[Sliding-window limit theorem]{timing} proves that the limit
exists and is continuous and strictly decreasing in \(\alpha\).
The bounds here are independent of that result. Only the sequential
schedule is covered by the logarithmic expansion \eqref{eq:boundedSeq}.
The constants in the bounded remainders may depend on the table,
in particular on gaps between distinct entropies and variances.

\subsection{Relation to earlier work}
For sequential announcements, fixing the seed and substituting
earlier outputs recursively gives the prefix strategies of
Maniches~\cite[Definition~1]{maniches}. Conversely, the random
strategy itself is a seed. For the rows \((1/4,3/4)\) and
\((1/2,1/2)\), the rate question in \cite[\S10]{maniches} was
answered in \cite{cui}. That paper proves the general sequential
rate \(h\) and, for this pair, convergence of the total excess above
\(n\) bits with explicit bounds on its limit. Its results for tables
approaching uniformity with \(n\) concern a different asymptotic
regime from the fixed-table expansions here.

Version~1.0 of this paper~\cite{vone} established the Main Theorem,
including the sublinear lookahead result, and the finite tree
comparison in Section~\ref{sec:tree}. The refinements here are the
bounded remainder for full preview, the sequential logarithmic
correction with bounded remainder, the criterion in
Corollary~\ref{cor:bounded} and the strict bounds for linear windows
in Section~\ref{sec:window}.

\subsection{Why the coefficients differ}
Full preview gives a minimum-entropy coupling problem across all
input words. For two fixed laws of unequal entropy
and their \(n\)-fold products, Yu and Tan~\cite[Corollary~6]{yt} obtain exponentially decaying
excess over the larger entropy. Here the marginal family includes
the product law for every word, and rows of the same maximum
entropy can have different variances.

The key quantity is the largest attainable upper tail of path
information at each threshold. Under full preview each test of
this tail fixes an input word. In the sequential case a test may
select a row of high variance while below the threshold and a row
of low variance once above it.
The idea of adaptively choosing among first-order optimal inputs of
different variances to improve second-order performance was introduced
in channel coding with feedback by Wagner, Shende and
Altu\u{g}~\cite{wsa}; in concurrent work on adaptive channel testing,
Lin~\cite{lin} obtains an analogous second-order coefficient governed
by extreme variances of optimal inputs via discrete Bellman comparison
with shifted thresholds. The resulting limiting profile
appears in the theory of sublinear expectations \cite{peng}.
For positive \(a\), our comparison function is the explicit
one-sided solution of Peng and Zhou \cite[Theorem~2]{pz}.
Chen, Epstein and Zhang~\cite[Corollary~A.3, (A.9)--(A.10)]{cez}
give the same limiting half-line probabilities for centered
increments under their rectangularity, finite-horizon equivalence
and moment assumptions. Our rows can have disjoint increment
supports. A direct comparison also permits negative means after
subtracting \(h\), the endpoint \(a=0\) and sums over growing blocks.
The entropy coefficients come from integrating both sides of the
resulting profiles.

\section{From a seed to a family of tail probabilities}\label{sec:tree}

Unfold the schedule into a finite tree. At an announcement node
the branches are the possible tuples of announced indices. At an
output node the branches are the possible outputs. Give the root
mass one. Copy a node's mass to each announcement branch and
split it at an output node according to the current row of \(W\).
Call these masses \(q_v\). Each is the mass of seeds reproducing
the indicated outputs when supplied with the indicated announcements.
Indeed, complete the announcements to any fixed word and marginalize
\eqref{eq:law} over the remaining outputs. The prefix is independent
of the chosen completion by the schedule. Conversely the resulting
leaf masses imply \eqref{eq:law}.

A \emph{test} \(\sigma\) keeps one branch at every announcement
node and all branches at every output node. Its decisions can depend
on the entire past. On its retained leaves \(L_\sigma\) the masses
sum to one. A deterministic plan makes the complementary choices,
keeping all announcements and one output at each output node.
Every plan meets every test in exactly one leaf.

Let \(I_\sigma\) be \(-\log_2 q_\ell\) on a random retained leaf of
positive mass \(q_\ell\). Set
\[
 T(t)=\max_\sigma\Pr\{I_\sigma\ge t\},
 \qquad D=\int_0^\infty T(t)\dd t .
\]
The maximizing test may change with \(t\). This is essential.
For example, in the opening pair each individual test has expected
path information \(4n\) by conditional expectation.

The lower bound below is the Shannon case of the information
spectrum bound of Shkel and Yadav~\cite[Corollary~1, (19)--(21)]{sy}
applied to the test leaf laws. Strict and inclusive tails give
the same integral. For static coupling, Compton et al.\ give the
profile bound and a greedy guarantee with additive constant
\((1+\log_2 e)/2\)~\cite[Theorems~3.4 and~4.2]{compton}.
A coupling of test leaves can assign conflicting outputs to a
shared history. We enforce consistency by the maximum-weight plan
removal of Celli et al.\ \cite[Algorithm~2 and Theorem~4]{celli},
using the sequential tree argument of \cite[Sections~2--3]{cui}
with a node for each batch of announcements.

\begin{lemma}\label{lem:finite}
For every finite schedule,
\[
 D\le C_n(r)\le D+\log_2 e.
\]
If the distinct positive leaf masses in descending order have
integer ratios between consecutive terms, then \(C_n(r)=D\).
\end{lemma}

\begin{proof}
Write \(p_z=\Pr\{Z=z\}\). Against any test, the leaf reached by
seed \(z\) has mass at least \(p_z\). Thus the tail of
\(-\log_2 p_Z\) dominates every test tail, giving the lower bound.

For the upper bound, initialize the residual masses at \(q_v\).
At an announcement node every child has the parent's residual
mass. At an output node the children's residual masses sum to the
parent's. Only the initial split uses the row probabilities.

At each iteration take the residual leaf masses as capacities
and propagate capacities toward the root by taking a maximum at
outputs and a minimum at announcements. By the two residual
identities, each capacity is at most the corresponding residual
mass and is positive whenever that mass is positive. Write \(g\)
for the root capacity. While \(g>0\), take a plan choosing maximizing
outputs. Capacities along the plan never decrease on descent,
so subtracting \(g\) at every retained node keeps residuals
nonnegative. Both identities persist since the plan retains every
announcement branch and exactly one output branch. Following
minimizing announcements within the plan reaches a leaf of capacity
exactly \(g\), which is exhausted. The weights are nonincreasing by
monotonicity of the capacity recursion. After finitely many steps
the root and hence all leaves have zero residual mass. The weights
sum to one and the plans reproduce the original leaf masses.

For \(0<u\le1\), stop just before the first removal of weight
\(g\le u\). The residual root mass is the probability that the
constructed seed has weight at most \(u\). If there is no such
removal this probability is zero. Otherwise a test following
minimizing announcements has every residual leaf mass at most \(g\).
The residual root mass is therefore at most
\[
 \max_\sigma\sum_{\ell\in L_\sigma}\min(q_\ell,u)
       =\max_\sigma \E\min(1,u2^{I_\sigma}).
\]
The nonincreasing left-continuous step function \(T\) is the
inclusive tail of a finite random variable \(J\).
Since \(J\) stochastically dominates every \(I_\sigma\), the last
display is bounded by \(\E\min(1,u2^J)\). For \(u=2^{-t}\) this
is \(\Pr\{J+E\ge t\}\), where \(E\) is independent and has tail
\(2^{-s}\) for \(s\ge0\). Integration gives the upper bound
\(D+1/\ln 2\).

For the assertion about integer ratios, fix a prospective weight
\(d>0\). The maximum number \(K_d\) of plans of this weight that
fit in the original tree, allowing repetitions, is
\[
 K_d=\min_\sigma\sum_{\ell\in L_\sigma}\lfloor q_\ell/d\rfloor .
\]
Indeed the integer leaf capacities add at outputs. At announcements
one takes the minimum, pairing lists of subplans across the branches
after truncating to their common length. This also constructs any
smaller number of plans.

Process the distinct positive masses from largest to smallest.
At level \(d\), all previous plan weights were multiples of \(d\).
If their total was \(s\), each test's sum of floors has fallen by
exactly \(s/d\), since each removed plan met it once. Pack the
remaining \(K_d-s/d\) plans of weight \(d\). The cumulative assigned
mass is now
\[
 dK_d=\min_\sigma\sum_{\ell\in L_\sigma}
 q_\ell\ind_{\{q_\ell\ge d\}}
 =1-\max_\sigma\Pr\{I_\sigma>-\log_2 d\}.
\]
The smallest level exhausts the root. The displayed cumulative
masses give precisely the law of \(J\) for the seed information,
including atoms at the thresholds, as the family of tests is finite.
\end{proof}

\subsection{Centering the information}
Put \(X_i=I_i-h\), \(\mu_i=\E X_i=h_i-h\), and let \(S_n\)
denote the sum of the successive increments under a test. Each
increment, conditionally on past outputs, has law \(X_i\) for
the selected row \(i\). In particular \(I_\sigma=nh+S_n\). Define
\[
 F_n^r(z)=\max_\sigma\Pr_\sigma\{S_n\ge z\sqrt n\}.
\]
We omit the superscript when the schedule is understood. Subtracting each
conditional mean gives martingale differences. Let \(M_n\) denote
their sum. Since \(S_n\le M_n\) and
\(\E M_n^2\le nV\), where \(V=\max_i s_i^2\), Chebyshev's
inequality gives
\begin{equation}\label{eq:dom}
 F_n(z)\le\min(1,V/z^2)\quad(z>0),\qquad
 1-F_n(z)\le\min(1,V/z^2)\quad(z<0).
\end{equation}
For the second bound use a single row from \(\M\) throughout.
By Lemma~\ref{lem:finite},
\begin{equation}\label{eq:integrate}
 \frac{C_n(r)-nh}{\sqrt n}
 =\int_0^\infty F_n(z)\dd z
  -\int_{-\infty}^0(1-F_n(z))\dd z + O(n^{-1/2}).
\end{equation}
Indeed \(F_n(z)=1\) below \(-h\sqrt n\). The bounds
\eqref{eq:dom} allow separate dominated convergence on both half-lines.

The exponential moment argument of \cite[Section~3.1]{cui} also
applies to arbitrary schedules.

\begin{proposition}\label{prop:flat}
If \(b=0\), the excess \(C_n(r)-nh\) is bounded uniformly in
\(n\) and the schedule.
\end{proposition}
\begin{proof}
Every maximizing row has \(X_i=0\) almost surely. For each other
row the derivative at zero of \(\E e^{\lambda X_i}\) is strictly
negative. Finiteness permits one \(\lambda>0\) for which all these
expectations are at most one. Conditional iteration gives
\(\E_\sigma e^{\lambda S_n}\le1\) for every test. The upper tail
at any excess \(u>0\) is at most \(e^{-\lambda u}\). The nonpositive
thresholds can all be met with certainty. Integrating in bits gives
\(0\le C_n(r)-nh\le 1/\lambda+\log_2 e\).
\end{proof}

For \(h=0\) every row is deterministic and a constant seed suffices.
Even if all row variances vanish, the excess can be positive.
For one request take uniform rows on two and three points, padding
with zeros. A seed specifies a coupling of the two answers and the
coupling itself suffices as a seed. Conditional on the three-point
answer \(j\), let \(t_j\) be the probability of the first binary answer.
The joint entropy is \(\log_2 3+\frac13\sum_{j=1}^3 H_2(t_j)\), where
\(H_2\) denotes binary entropy. By concavity the minimum subject to
\(0\le t_j\le1\) and \(\sum_jt_j=3/2\) occurs at a vertex. The vertices
are the permutations of \((0,1/2,1)\), so the excess is \(1/3\) bit.

\section{Full preview}\label{sec:full}

Proposition~\ref{prop:flat} proves \eqref{eq:boundedFull} when
\(b=0\). In this section and Section~\ref{sec:seq} take \(b>0\). Write \(\Phi\) and \(\phi\)
for the standard normal distribution function and density. We
use \(\Phi(-u/0)=0\) for \(u>0\).

\begin{proposition}\label{prop:full}
For \(u>0\) the limiting probabilities with full preview satisfy
\[
 \lim_n F_n^{\pv}(u)=\Phi(-u/b),\qquad
 \lim_n (1-F_n^{\pv}(-u))=\Phi(-u/a).
\]
\end{proposition}
\begin{proof}
A test selects the whole word before observing any output.
The increments are independent. Fix a threshold \(z\ne0\) and
take maximizing words on a subsequence attaining the limit superior
of their hit probabilities. Write \(N_i\) for their row counts.
By further extraction suppose that \(N_i/n\to p_i\) and
\(-\sum_i N_i\mu_i/\sqrt n\to d\in[0,\infty]\).
If \(d=\infty\), the variance bound \(nV\) forces the hit
probabilities to zero.

For \(d<\infty\), only \(O(\sqrt n)\) positions can use rows outside
\(\M\), by the fixed positive entropy gaps. For each \(p_i>0\)
the ordinary central limit theorem applies to the centered sum for
that row. A group with \(p_i=0\) contributes vanishing variance
after division by \(\sqrt n\). Independence of the groups gives
\[
 S_n/\sqrt n\ \Longrightarrow\ sG-d,\qquad
 s^2=\sum_{i\in\M}p_i s_i^2\in[a^2,b^2],\quad G\sim N(0,1).
\]
If \(s>0\), the limiting probability \(\Phi(-(z+d)/s)\) is at most
\(\Phi(-z/b)\) for \(z>0\), and at most \(\Phi(-z/a)\) for \(z<0\),
with the latter bound interpreted as one when \(a=0\).
When \(s=0\) the positive threshold probability tends to zero and
the bound one suffices on the negative side, even at \(z=-d\).
Constant words attaining \(b\) or \(a\), respectively, reach the
bounds by the usual central limit theorem or a deterministic zero sum.
\end{proof}

\subsection{A common quantile for all words}

A bound on the error for each \emph{expected} tail integral would
leave a problem when the maximizing word changes with the threshold.
We bound the error at a common normal quantile instead. Write
\(Q_X(u)=\inf\{x:\Pr(X\le x)\ge u\}\), \(0<u<1\).

The argument uses classical tail and quantile estimates.
Fan, Grama and Liu~\cite[Theorem~2.1, (14)--(15)]{fgl} give a
saddlepoint estimate for strict upper tails under Bernstein's
condition. Mason and Zhou~\cite[Theorem~1 and Remark~1]{mz}
derive a quadratic quantile coupling bound on a central region
from two-sided relative tail estimates. We give a direct version
scaled by the total standard deviation, with an error integrable
in the same normal coordinate for all words.

\begin{lemma}\label{lem:quantile}
Let \(X\) be a sum of independent centered variables of absolute
value at most one and let \(s^2=\E X^2\). An absolute constant \(K\)
satisfies
\[
 |Q_X(\Phi(z))-sz|\le K(1+z^2)\qquad(z\in\mathbb R).
\]
\end{lemma}
\begin{proof}
We include the normal approximation argument to make the uniformity
in small variances and the treatment of atoms explicit.

\smallskip
\noindent\emph{A distribution function estimate.}
Let \(Y=\sum_j Y_j\) have variance one, with independent summands
satisfying \(\E Y_j=0\) and \(|Y_j|\le d\) for every \(j\).
Choose an index independently with probabilities \(\E Y_j^2\),
which sum to one. Given index \(j\), replace \(Y_j\) by
\(VY_j^\square\), using independent fresh draws of \(V\) uniform on
\([0,1]\) and \(Y_j^\square\) from the law of \(Y_j\) weighted by
\(y^2/\E Y_j^2\). Omit zero variances. Since \(Y_j^\square\ne0\)
almost surely, uniform scaling makes the new sum \(Y^*\) absolutely
continuous. Also \(|Y^*-Y|\le2d\). Subtracting
\(f(Y-Y_j)\) inside each \(\E Y_j f(Y)\) and integrating the
derivative gives
\(\E Yf(Y)=\E f'(Y^*)\) for Lipschitz \(f\).
Taking \(f'\) equal to an interval indicator and centering the
range gives \(\Pr(Y^*\in J)\le |J|/2\) for any bounded interval \(J\).
For fixed \(x\) put
\[
 f(y)=e^{y^2/2}\int_{-\infty}^y
       (\ind_{\{u\le x\}}-\Phi(x))e^{-u^2/2}\dd u .
\]
Using either tail of the integral yields \(0\le f\le\sqrt{\pi/2}\),
\(|yf(y)|\le1\). Define \(f'=yf+\ind_{\{y\le x\}}-\Phi(x)\)
also at the corner, so \(|f'|\le2\). The distribution function
error is \(\E[f'(Y)-f'(Y^*)]\). The product term costs at most
\(2d(\sqrt{\pi/2}+2\E|Y|)\), and the indicator term at most
\(\Pr(|Y^*-x|\le2d)\le2d\). Thus the absolute error is at most \(10d\).

\smallskip
\noindent\emph{Tails under a change of measure.}
For large \(s\) and \(0\le x\le cs\) with \(c>0\) sufficiently small,
we claim
\begin{equation}\label{eq:tilt}
 \left|\ln\frac{\Pr(X\ge sx)}{\Phi(-x)}\right|
       \le K_0(1+x^3)/s .
\end{equation}
The estimate also holds for strict tails and for \(-X\).
Write \(H(t)=\ln\E e^{tX}\). Under the density \(e^{tX-H(t)}\)
the summands remain independent and their centered versions are
bounded by two. Thus \(|H'''|\le2H''\) by the third centered moment
formula, and \(H''(t)=s^2 e^{O(t)}\) near zero for \(t\ge0\).
Integration gives a solution of \(H'(t)=sx\) with
\[
 t=x/s+O(x^2/s^2),\quad s_t=\sqrt{H''(t)}=s(1+O(x/s)),\quad
 tsx-H(t)=x^2/2+O(x^3/s).
\]
Under this law the distribution function of \((X-sx)/s_t\) is
within \(20/s_t\) of \(\Phi\). For \(v=ts_t=x+O(x^2/s)\), integrating
\(e^{-vy}\ind_{\{y\ge0\}}\), of variation at most two even if zero
is excluded, gives
\[
 \Pr(X\ge sx)=e^{H(t)-tsx}\big[R(v)+O(1/s)\big],\qquad
 R(v)=\int_0^\infty e^{-vy}\phi(y)\dd y .
\]
Integrate up to \(1/(1+v)\) for \(R(v)\ge c_1/(1+v)\).
Also \(|R'(v)|\le C/(1+v)^2\), so \((\ln R)'\) is bounded.
The relative error is \(O((1+x)/s)\), at most one half upon
decreasing \(c\) and increasing the minimum \(s\). Since
\(\Phi(-x)=e^{-x^2/2}R(x)\), this proves \eqref{eq:tilt}.

\smallskip
\noindent\emph{Inversion.}
Take \(A\) sufficiently large, then \(s_0\) large and \(c'>0\)
small. For \(s\ge s_0,\ |z|\le c's\), write
\(d_z=A(1+z^2)/s\), so \(d_z\le(1+|z|)/4\) and
\(|z|+d_z\le cs\). At \(|z|\le1\) the distribution function
estimate with \(d=1/s\) and \(\min_{[-2,2]}\phi>0\) bracket
\(\Phi(z)\) strictly at \(s(z\pm d_z)\). For \(z>1\),
\(\phi(u)/\Phi(-u)\ge u\) for \(u>0\), so either displacement
changes the normal log tail by at least \(zd_z/2\), more than
\(K_0(1+(z+d_z)^3)/s\). Consequently
\[
 \Pr(X\ge s(z+d_z))<\Phi(-z)<\Pr(X>s(z-d_z)).
\]
For \(z<-1\), applying the same strict and inclusive tail bounds
to \(-X\) gives
\[
 \Pr(X\le s(z-d_z))<\Phi(z)<\Pr(X<s(z+d_z)).
\]
Thus the brackets need no symmetry convention for quantiles at atoms.

In the remaining region \(s^2\le C_1(1+z^2)\). Boundedness and
centering give \(\E e^{\pm X}\le e^{C_2s^2}\) by multiplication.
For a large absolute \(B\), Markov's inequality then gives
\(\Pr(|X|\ge B(1+z^2))<\Phi(-|z|)\), using
\(\Phi(-|z|)\ge\phi(|z|+1)\). Both the quantile and \(sz\) are
\(O(1+z^2)\) here, including \(s=0\).
\end{proof}

\begin{proof}[Proof of the full-preview estimate in Theorem~\ref{thm:bounded}]
For a word \(w\) let \(I_w\) be its information, \(s_w\) its standard
deviation and \(d_w=nh-\E I_w\). For \(G\) standard normal,
\(U=\Phi(G)\) is uniform. At each threshold the events
\(Q_{I_w}(U)\ge t\) are nested upper intervals in \(U\), with left
endpoint \(\Pr(I_w<t)\) up to a null set. Their finite union
therefore has the largest of their probabilities.
The integration variable \(U\) gives the identity
\[
 D=\E\max_w Q_{I_w}(U).
\]
The discrete seed still comes from Lemma~\ref{lem:finite}.
Rescaling Lemma~\ref{lem:quantile} by a common bound for
\(|I_i-h_i|\) gives, simultaneously for all words,
\[
 |Q_{I_w}(\Phi(z))-(nh-d_w+s_w z)|\le K_W(1+z^2).
\]
If \(k\) positions are outside \(\M\), then \(d_w\ge\delta k\)
for the smallest positive entropy gap \(\delta\) (take one if
there are no such positions). Replace them by maximizing rows.
The norm of the vector of row standard deviations changes by at
most \(\sqrt{kV}\), and its new value lies in
\([a\sqrt n,b\sqrt n]\). Constant endpoint words and completion of
the square yield
\[
 0\le\max_w(s_w z-d_w)-\sqrt n\max(az,bz)
 \le\sup_{u\ge0}(\sqrt V|z|u-\delta u^2)=Vz^2/(4\delta).
\]
Taking the maximum over words preserves the pointwise error
\(K_W(1+z^2)\), whose expectation at \(G\) is \(2K_W\). Now use
\(\E\max(aG,bG)=(b-a)/\sqrt{2\pi}\).
Lemma~\ref{lem:finite} adds at most \(\log_2 e\) to this estimate.
\end{proof}

\section{Sequential announcements}\label{sec:seq}

For a signed surplus \(x\) above a fixed target, the probability of
success with \(m\) draws left satisfies the recursion
\begin{equation}\label{eq:bell}
 f_0(x)=\ind_{\{x\ge0\}},\qquad
 f_{m+1}(x)=(\T f_m)(x),\qquad
 (\T v)(x)=\max_i\E v(x+X_i).
\end{equation}
The test sees the entire past. Since all future choices are available
at each stage, backward induction gives \eqref{eq:bell} even when
distinct outputs have the same information. In particular
\(F_n^{\on}(z)=f_n(-z\sqrt n)\).

\begin{proposition}\label{prop:seq}
For \(u>0\),
\begin{align*}
 \lim_n F_n^{\on}(u)&=\frac{2b}{a+b}\Phi(-u/b),\\
 \lim_n (1-F_n^{\on}(-u))&=\frac{2a}{a+b}\Phi(-u/a).
\end{align*}
The same limits hold for a family of recursions in which, at horizon
\(n\), all choices have mean zero, the extreme standard deviations
are fixed at \(a,b\), and the fourth moments are bounded by a common
constant. The finite set of choices may then depend on \(n\).
\end{proposition}

\begin{proof}
We first consider \(a>0\). For \(t>0\) set \(U(t,x)=g(x/\sqrt t)\),
where
\begin{equation}\label{eq:g}
 g(v)=
 \begin{cases}
  \dfrac{2b}{a+b}\Phi(v/b),&v\le0,\\[4pt]
  1-\dfrac{2a}{a+b}\Phi(-v/a),&v>0.
 \end{cases}
\end{equation}
For \(\rho=b\) on the left and \(\rho=a\) on the right,
\[
 g'(v)=\frac{2}{a+b}\phi(v/\rho),\qquad
 g''(v)=-\frac{v}{\rho^2}g'(v).
\]
The values and first two derivatives agree at zero. The second
derivative is globally Lipschitz because the one-sided third
derivatives are bounded. Convexity on the left and concavity on
the right give the equation
\begin{equation}\label{eq:pde}
 U_t=\tfrac12\max_{\rho\in\{a,b\}}\rho^2 U_{xx}.
\end{equation}

\smallskip
\noindent\emph{One step of the recursion.}
For \(t\ge1\) we claim the uniform estimate
\begin{equation}\label{eq:local}
 \big|(\T U(t,\cdot))(x)-U(t+1,x)\big|\le K t^{-3/2}.
\end{equation}
Indeed, with derivatives evaluated at \((t,x)\),
\[
 \E U(t,x+X_i)=U+\mu_i U_x+
             \tfrac12\E[X_i^2]U_{xx}+O(t^{-3/2}).
\]
The Lipschitz constant of \(U_{xx}\) is \(O(t^{-3/2})\), and
the error uses only a uniform bound on third absolute moments.
Maximizing over the mean-zero rows gives \(U+U_t+O(t^{-3/2})\)
by \eqref{eq:pde}. For \(v=x/\sqrt t\),
\(U_{tt}=(3vg'(v)+v^2g''(v))/(4t^2)\) is uniformly \(O(t^{-2})\),
so the time expansion costs less than the claimed error.

If there are rows with negative means, let
\(\eta=\min_{i\notin\M}(-\mu_i)>0\). Relative to the maximizing
quadratic term from a centered row, a negative-mean row contributes
at most
\[
 -\eta U_x+K_1|U_{xx}|+O(t^{-3/2}).
\]
In \(|x|\le\epsilon t\) the ratio
\(|U_{xx}|/U_x=|x|/(\rho^2t)\le\epsilon/a^2\).
Take \(\epsilon>0\) small enough to absorb the curvature term.
Outside this region both derivatives decay exponentially in \(t\)
by the Gaussian formulas. This proves \eqref{eq:local}.
For a changing family of centered choices the entire drift argument
is unnecessary, and \(K\) is uniform by the fourth moment assumption.

\smallskip
\noindent\emph{The discontinuous starting value.}
Choose \(t_0=n^{1/2}\) and \(L=n^{1/3}\). Since \(L/\sqrt{t_0}\to
\infty\), there is a \(\delta_n\to0\) such that
\[
 U(t_0,x-L)-\delta_n\le f_0(x)\le U(t_0,x+L)+\delta_n
 \quad\text{for all }x.
\]
The operator \(\T\) preserves order and commutes with translations
of the argument and addition of constants. Applying \eqref{eq:local}
at each step shows that \(f_n(x)\) lies between the same two shifted
functions at time \(t_0+n\), up to error
\[
 \delta_n+K\sum_{j=0}^{n-1}(t_0+j)^{-3/2}
         =\delta_n+O(t_0^{-1/2}).
\]
At \(x=-z\sqrt n\) both shifted functions tend to \(g(-z)\).

\smallskip
\noindent\emph{Zero minimum variance.}
Suppose \(a=0<b\). A zero increment is available, so \(f_m(x)=1\)
for \(x\ge0\). Use the smooth extension
\[
 U(t,x)=2\Phi(x/(b\sqrt t))\qquad(-\infty<x<\infty).
\]
For \(x<0\) the function is convex and \eqref{eq:pde} holds there.
The proof of \eqref{eq:local} holds at all such \(x\) with \(b\)
in the derivative ratio. The Taylor estimate uses the smooth
extension on the whole line, including steps that cross zero.

For the upper bound use \(U(t,x)\) without translation. It dominates
one on \(x\ge0\), so the comparison propagates from \(f_0\) on the
negative half-line with just the summed local errors. For the lower
bound use \(U(t,x-L)\). It is at most \(U(t_0,-L)=o(1)\) for
\(x<0\) at the initial time. In a backward step from \(x<0\), put
\(y=x+X_i\). For \(y<0\) use the inductive lower bound. For
\(0\le y\le L\), \(U(t,y-L)\le1=f_m(y)\). For \(y>L\) the
comparison can lose at most one since \(U\le2\). This last case
requires \(X_i>L\). Its total contribution to the error is at most
\[
 n\max_i\Pr\{X_i>L\}\le
       nL^{-4}\max_i\E X_i^4=O(n^{-1/3}).
\]
Thus the same limiting comparison applies on \(x<0\). On \(x\ge0\)
the value is already known. This proves both assertions.
\end{proof}

\section{Sublinear lookahead and integration}

For the next proposition take \(b>0\). If \(b=0\), both profiles tend
to zero at positive thresholds and equal one at negative thresholds
by the proof of Proposition~\ref{prop:flat}.

\begin{proposition}\label{prop:sub}
If \(w_n=o(n)\), then for each fixed \(z\ne0\),
\(F_n^r(z)-F_n^{\on}(z)\to0\).
\end{proposition}

\begin{proof}
An online test can simulate the earlier choices of any test under
schedule \(r\), storing them until needed. Thus \(F_n^r\le F_n^{\on}\).
To prove the reverse asymptotic inequality, put
\[
 k=\left\lfloor\sqrt{\frac{n}{w_n+1}}\right\rfloor,\qquad
 m=\lfloor n/k\rfloor-w_n.
\]
Then \(k\to\infty\), \(k(w_n+1)=o(n)\) and \(km/n\to1\).
Form \(k\) consecutive groups of \(w_n+m\) positions, each with
\(w_n\) buffer positions followed by a main block of length \(m\).
Use a fixed maximizing row in every buffer and in leftover positions.

For a group starting at position \(s\), no index of its main block
can be announced before \(s\), since
each such \(j\) satisfies \(r_j\ge j-w_n\ge s\). The test can
therefore decide at \(s\), before the output at \(s\), to use one
row throughout that block. It bases the choice only on the
previous main blocks and supplies the chosen indices at their
prescribed times. If no index is due at \(s\), the same choice can
be computed at the first relevant announcement using only the history
through output \(s-1\). This also covers \(w_n=0\) and simultaneous
announcements.

Allow the two maximizing rows of standard deviations \(a\) and \(b\).
Conditionally on the block choice, its sum divided by \(\sqrt m\)
has the law of \(B_{i,m}=m^{-1/2}\sum_{j=1}^m X_{i,j}\) for
independent copies \(X_{i,j}\) of \(X_i\). It has mean zero,
variance \(s_i^2\), and
\[
 \E B_{i,m}^4=\frac{\E X_i^4}{m}
             +3\frac{m-1}{m}s_i^4.
\]
Thus Proposition~\ref{prop:seq} applies to \(k\) successive
normalized block sums uniformly in the block length.

Write \(A\) for the unnormalized sum over the main blocks and
\(R\) for the remaining sum. By martingale orthogonality
\(\E R^2\le V(n-km)=o(n)\). Fix \(\epsilon>0\) small enough that
\(z+2\epsilon\) and \(z\) have the same sign. Eventually
\((z+2\epsilon)\sqrt{km}\ge(z+\epsilon)\sqrt n\).
Choose the block test maximizing the probability of
\(A\ge(z+2\epsilon)\sqrt{km}\). Then
\[
 F_n^r(z)\ge\Pr\{A\ge(z+2\epsilon)\sqrt{km}\}
                      -\Pr\{|R|>\epsilon\sqrt n\}.
\]
The second term vanishes. Taking the lower limit and then letting
\(\epsilon\downarrow0\) gives the required bound by continuity
of the profile away from zero.
\end{proof}

\begin{proof}[Proof of the main theorem]
Proposition~\ref{prop:flat} covers \(b=0\). For \(b>0\), apply
\eqref{eq:integrate} and \eqref{eq:dom} to the limits just proved.
For \(s\ge0\), integration in the opposite order gives
\[
 \int_0^\infty\Phi(-u/s)\dd u
   =s\int_0^\infty v\phi(v)\dd v=\frac{s}{\sqrt{2\pi}} .
\]
Under full preview the two integrals contribute
\((b-a)/\sqrt{2\pi}\) in total. For sequential announcements and
sublinear lookahead the difference is
\[
 \frac{2b^2-2a^2}{(a+b)\sqrt{2\pi}}
          =\sqrt{\frac2\pi}\,(b-a).
\]
This yields \eqref{eq:seq} and \eqref{eq:preview}.
\end{proof}

\section{The logarithmic term for sequential announcements}\label{sec:log}

A logarithmic factor already arises in martingale normal
approximation. Bolthausen's example~\cite{bolthausen}, as discussed
after Corollary~2.4 in \cite{fs}, shows that the Kolmogorov error can
be of order \((\ln n)/\sqrt n\) even for bounded martingale differences
of unit conditional variance. Wu et al.\ \cite[Theorem~1]{wu} give
a bound of order \(1/\sqrt n\) in that setting when the conditional
third moments vanish. A uniform distribution function bound alone
cannot be integrated over the whole line. In \eqref{eq:boundedSeq}
we optimize separately at each threshold and compute the coefficient
after integration. In particular, for equal positive variances the
common third moment in Corollary~\ref{cor:bounded} may be nonzero.

We prove \eqref{eq:boundedSeq}. The comparison in
Section~\ref{sec:seq} controlled each fixed normalized threshold.
Here we need an error integrable over all thresholds on the original
scale. Put \(P_i f(x)=\E f(x+X_i)\). By Lemma~\ref{lem:finite},
\begin{equation}\label{eq:area}
 0\le C_n^{\on}-nh-\int_{\mathbb R}(f_n-f_0)\dd x\le\log_2 e .
\end{equation}
Throughout this section \(W\) is fixed and \(b>0\).
Let \(K=\max_i\|X_i\|_\infty\).

\subsection{Matching at zero}
For \(a>0\) use \(g\) from \eqref{eq:g}, with \(\rho=b\) on
\(v<0\) and \(\rho=a\) on \(v>0\). For \(a=0\) use only \(v<0\)
and \(g(v)=2\Phi(v/b)\), \(\rho=b\). On each open half-line put
\[
 d(v)=\tfrac16\max_{i\in\M:\,s_i=\rho}\{m_i g'''(v)\},\qquad
 (\rho^2q'+vq)'=2(\kappa g'-d),\qquad q(0)=0 .
\]
Write \(m_{-,\rho}=\min_{i\in\M:\,s_i=\rho} m_i\).
Where \(g'''<0\), this minimum attains the maximum in \(d\). Thus
\[
 6d(v)=m_{-,\rho}g'''(v)+\Delta_\rho\max\{g'''(v),0\}.
\]
The correction \(q\) cancels the cubic term for a maximizing row
at that endpoint. Define \(J(v)\) by integrating
\(2(\kappa g'-d)\) from \(-\infty\) to \(v\) on the left and from
\(+\infty\) to \(v\) on the right, with the indicated orientation. Then
\[
 q(v)=e^{-v^2/(2\rho^2)}
         \int_0^v e^{u^2/(2\rho^2)}J(u)\,\frac{\dd u}{\rho^2}.
\]
For \(a>0\), matching \(q'(0-)=q'(0+)\) requires exactly
\[
 \kappa\int_{\mathbb R}\frac{g'}{\rho^2}\dd v
       =\int_{\mathbb R}\frac{d}{\rho^2}\dd v .
\]
Indeed \(q'(0\pm)=J(0\pm)/\rho^2\) with the corresponding
one-sided value of \(\rho\). Each half-line contributes
\(1/((a+b)\rho)\) to the integral multiplying \(\kappa\), giving
\(1/(ab)\) in total. On either half-line
\(g'''=((v/\rho)^2-1)g'/\rho^2\), with integral zero.
Since \(\int_1^\infty (u^2-1)\phi(u)\dd u=\phi(1)\), that
half-line contributes \(\Delta_\rho\phi(1)/(3(a+b)\rho^3)\)
to the right side. This gives precisely the coefficient in
Theorem~\ref{thm:bounded}. For \(a=0\) set \(\kappa=0\).
There is just one half-line, with prescribed value at the origin.
We verify the boundary comparison below.

Gaussian tail integration gives \(|J|/g'=O(1+|v|)\).
The formula and differential equation then bound \(q\) and its
first three piecewise derivatives by a fixed polynomial in
\(1+|v|\) times \(g'\). In particular \(q'\) is globally Lipschitz.
On each closed half-line \(q''\) is Lipschitz up to its one-sided
value at zero, since \(d\) is continuous there with bounded
piecewise derivative, including at the switch \(|v|=\rho\).
We do not require agreement of \(q''\) or \(g'''\) across zero.
For steps crossing zero when \(a=0\), extend \(g=2\Phi(v/b)\)
smoothly and extend \(q\) on the right by its left quadratic
Taylor polynomial times a smooth cutoff equal to one near zero.

\subsection{A local comparison across the join}

Take a smooth cutoff \(0\le\chi\le1\), equal to one on \([-1,1]\)
and zero outside \([-2,2]\). For \(\epsilon\in\{+1,-1\}\) set
\begin{align*}
 w(v)&=(1+v^2)^{-2},&
 p_t(v)&=w(v)-D_0\chi(v)\sqrt{v^2+t^{-1/2}},\\
 v&=\frac{x+\kappa\ln t+\epsilon[4A(1-t^{-1/4})+L_0]}{\sqrt t},&
 H_\epsilon(t,x)&=g(v)+t^{-1/2}q(v)+\epsilon t^{-3/4}p_t(v).
\end{align*}
Here \(D_0,A,L_0>0\) will be constants. The additional translation
has bounded size. The rounded corner in \(p_t\) controls the error
of steps for which the two one-sided cubic expansions disagree.

\begin{lemma}\label{lem:barrier}
One can choose \(D_0,A\) and \(t_0\), independently of \(L_0>K\),
so that for integers \(t\ge t_0\)
\begin{align*}
 H_+(t+1,x)&\ge\max_{i\in\M} P_i H_+(t,x)
                  &&\text{if } H_+(t+1,x)<1,\\
 H_-(t+1,x)&\le\max_{i\in\M} P_i H_-(t,x).
\end{align*}
For \(a=0\) only \(x<0\) is required. Here \(P_i\) acts on \(x\).
\end{lemma}

\begin{proof}
When \(a=0\), \(H_+\ge1\) at \(v\ge0\) for all large \(t\).
Indeed \(g(0)=1,\ q(0)=0,\ p_t(0)=1-D_0t^{-1/4}>0\),
and the profile has strictly positive derivative in a fixed
neighborhood of zero. Farther right \(g-1\) is bounded below by
a positive constant. Thus in the upper comparison \(v\) at time
\(t+1\) is negative, and so is \(v\) at time \(t\), since its
numerator is increasing. In the lower comparison \(x<0\) already
implies \(v<0\).

Write \(v_1\) for the value of \(v\) at \(t+1\) with \(x\) fixed.
Uniformly in \(L_0\),
\[
 v_1-v=-\frac{v}{2t}+\frac{\kappa}{t^{3/2}}
       +\frac{\epsilon A}{t^{7/4}}+O_A((1+|v|)t^{-2}).
\]
For a centered row let \(R_i\) be the time-\((t+1)\) value minus
the expected time-\(t\) value after a step, for the part
\(g+t^{-1/2}q\) of \(H_\epsilon\). Off the strip
\(|v|\le R/\sqrt t\), where \(R>K+1\), Taylor expansion gives
\begin{align}
 R_i&=t^{-1}A_i+t^{-3/2}B_i+\epsilon A t^{-7/4}g'
               +O_A(t^{-2}w),\label{eq:offstrip}\\
 A_i&=(\rho^2-s_i^2)g''/2,\qquad
 B_i=\kappa g'-(q+vq'+s_i^2q'')/2-m_i g'''/6 .\notag
\end{align}
Indeed the spatial segment stays on one side. Expand \(g\)
through degree three and \(q\) through degree two, using the
one-sided Lipschitz bound for \(q''\). The linear time expansion
uses \(-vg'=\rho^2g''\). Its discarded terms are bounded by
\(O_A(t^{-2}w)\) since Gaussian derivatives times any fixed
polynomial are \(O(w)\) and \(1+|v|\) stays comparable along
both segments.

Here \(A_i\ge0\). For \(s_i=\rho\), \(A_i=0\) and
\(B_i=d-m_i g'''/6\ge0\), with equality for an available row.
Use such a row for the lower bound. For other centered rows
\(A_i\ge c|v|g'\) by the fixed variance gaps, while
\(|B_i|\le C(1+|v|)^m g'\) for fixed \(C,m\).
For \(R/\sqrt t<|v|\le1\) choose \(R\) large enough that
\(\sqrt t A_i\ge |B_i|\). This still holds for
\(1<|v|\le N\sqrt{\ln t}\) once \(t\) is large, for each fixed
\(N\). Beyond that point take \(N\) sufficiently large that
\(t^{-3/2}|B_i|=o(t^{-7/4}w)\).

On the strip we use only \(g''(0)=0\), the Lipschitz bounds
for \(g''\) and \(q'\), and centering. Spatial Taylor expansion
through degrees two and one, respectively, now gives
\begin{equation}\label{eq:strip}
 |R_i-\epsilon A t^{-7/4}g'|
       \le C_R t^{-3/2}+O_A(t^{-2})
\end{equation}
with \(C_R\) independent of \(D_0,A\). In particular we have made
no cubic expansion through the join.

To control both errors define the unsigned correction residual
\[
 B_i^*=(t+1)^{-3/4}p_{t+1}(v_1)
          -t^{-3/4}\E p_t(v+X_i/\sqrt t).
\]
For some fixed \(M>3\), and all sufficiently large \(t\), it satisfies
\begin{equation}\label{eq:cusp}
 B_i^*\ge t^{-7/4}
 \big(c w\ind_{\{|v|>M\}}-C_{D_0,M}\ind_{\{|v|\le M\}}\big)
 +\frac{D_0s_i^2}{4t^{3/2}}\ind_{\{|v|\le R/\sqrt t\}} .
\end{equation}
Indeed for \(|v|>M\) only \(w\) occurs. After division by
\(t^{-7/4}w\) the residual is
\[
 -\tfrac34-\frac{vw'}{2w}-\frac{s_i^2w''}{2w}+o(1).
\]
The error is uniform since \((1+|v|)^j|w^{(j)}|\le C_jw\) for
\(j\le3\), and the displayed main part tends to \(5/4\) at either
infinity. On \(|v|\le M\) the time contribution is bounded by
\(C_{D_0,M}t^{-7/4}\) in absolute value, using
\(|p_t|+|p_t'|+|t\partial_t p_t|=O_{D_0}(1)\) and
\(|v_1-v|\le C_M/t\) for \(t\) sufficiently large depending on \(A\).
For the spatial contribution the second derivative of \(p_t\)
is bounded \emph{above} uniformly. The negative square root is
concave where the cutoff is constant one. On the strip the entire
step segment has \(|u|\le(R+K)/\sqrt t\), so there
\[
 \left(\sqrt{u^2+t^{-1/2}}\right)''
       =\frac{t^{-1/2}}{(u^2+t^{-1/2})^{3/2}}\ge\tfrac12 t^{1/4}.
\]
Integrating the second derivative bound along each step and using
\(\E X_i=0\) proves \eqref{eq:cusp}. This argument needs no bound
on a third derivative of the rounded corner.

The total residual is \(R_i+\epsilon B_i^*\).
With \(R\) fixed choose \(D_0\) so that \(D_0s_i^2/4>C_R+1\)
for every positive-variance centered row. Next take \(A\) so large
that \(Ag'>C_{D_0,M}+1\) on the relevant compact interval.
Equations \eqref{eq:offstrip}--\eqref{eq:cusp} give the required
signs for all large \(t\), using a row with \(s_i=\rho\) for the
lower bound.

The remaining case is the upper bound for an identity step
\(X_i=0\) when \(a=0\). Off the strip the preceding comparison
already applies. On the strip there is no spatial error. The
time expansion alone gives
\[
 R_i=-vg'/(2t)-(q+vq')/(2t^{3/2})+At^{-7/4}g'+O_A(t^{-2}).
\]
Here \(v<0\), and \(q+vq'=O(|v|)\) because \(q(0)=0\).
The first term controls the second, and the choice of \(A\)
controls the compact error in \eqref{eq:cusp}.
\end{proof}

\subsection{The upper bound for rows of smaller entropy}

Put \(G_t(v)=g(v)+t^{-1/2}q(v)+t^{-3/4}p_t(v)\), so that
\(H_+(t,x)=G_t(v)\). Where \mbox{\(H_+(t+1,x)<1\)}, we claim
\begin{equation}\label{eq:slope}
 G_t'(v)>0,\qquad
 \sup_{|u-v|\le K/\sqrt t}|G_t''(u)|=o(\sqrt t\,G_t'(v)).
\end{equation}
The supremum uses one-sided values at the join. Since \(G_t'\)
is continuous, this suffices for the integral Taylor remainder.

Here are details of the tail estimates. Fix \(T=N\sqrt{\ln t}\)
with \(N\) large. On the relevant half-lines with \(|v|\ge T-1\),
the Gaussian tail, \(g'\), \(g''\), \(q\) and its first two
derivatives are \(o(t^{-3/4}w(v)/(1+|v|))\). This follows directly
from their polynomial times Gaussian bounds. For \(|v|\le 2T\),
\(t^{-1/2}|q'|=o(g')\), and \(t^{-1/2}|q|\) is small relative to
the Gaussian tail at the corresponding infinity. Here we use
\(\Phi(-z)\asymp\phi(z)/(1+z)\) for \(z\ge0\), obtained by
integrating on \([z,z+1/(1+z)]\) for the lower bound and by the
Gaussian tail inequality for the upper bound. On a fixed compact
interval \eqref{eq:slope} follows from \(g'>0\) and
\(t^{-3/4}|p_t''|=O_{D_0}(t^{-1/2})\).

For \(v<-T\), \(G_t'\) is asymptotic to \(t^{-3/4}w'>0\),
and \(|w''(u)|=O(w'(v))\) in the indicated neighborhood.
For \(-T\le v<-3\) the derivative is at least
\(g'/2+t^{-3/4}w'\). The nearby Gaussian densities are comparable
and the ratio of the second derivative bound to this slope grows
at most polynomially in \(1+T\). This proves \eqref{eq:slope}
on the negative side.

Only \(a>0\) needs the positive tail. For \(v>3\) the next
coordinate \(v_1\) is positive. Since \(G_{t+1}(v_1)<1\), the
far-tail bound implies \(v_1<N\sqrt{\ln(t+1)}\), hence
\(v\le 2T\) for large \(t\). The same inequality gives
\[
 t^{-3/4}w(v)\le C g'(v)/(1+v),
\]
by the tail estimate at \(v_1\), since
\(v_1-v=O((1+v)/t)\) makes the two densities comparable.
Consequently \(t^{-3/4}|w'(v)|/g'(v)\le C'/(1+v)^2\), less
than \(1/4\) sufficiently far out. On the remaining compact
interval it tends uniformly to zero. This proves the positive
slope and again the second derivative ratio is at most polynomial
in \(1+T\). Without the condition \(H_+(t+1,x)<1\), the algebraic
term could give a negative slope in this tail.

For \(i\notin\M,\ j\in\M\), equation \eqref{eq:slope} now gives
\[
 (P_i-P_j)H_+(t,x)
     =(\mu_i+o(1))G_t'(v)/\sqrt t<0 .
\]
The last inequality uses the fixed positive gap in row entropies.
At all other points the probability bound \(f_{m+1}\le1\) suffices.

\subsection{Initial comparison and integration}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:bounded}]
For \(a>0\) the same tail estimates give \(H_+\ge0,\ H_-\le1\)
everywhere for large \(t\), and \(H_+\ge1\) sufficiently far right,
\(H_-\le0\) sufficiently far left in their respective coordinates.
Indeed on compact sets \(0<g<1\), in the intermediate tails \(q\)
after scaling is small relative to the nearer tail probability
and \(p_t=w>0\), and beyond \(T\) the algebraic term dominates.
Fix a sufficiently large \(t_0\), then take \(L_0>K\) large enough
that \(H_-(t_0,x)\le f_0(x)\le H_+(t_0,x)\) identically.
Lemma~\ref{lem:barrier}, the preceding drift estimate and
monotonicity of \(\T\) propagate this comparison to \(f_n\) at
\(t=t_0+n\).

For \(a=0\) use the same initialization on \(x<0\) only.
The upper bound holds on \(x\ge0\) since its coordinate is
positive there. The lower bound needs \(0\le x\le K\) only, for
steps from \(x<0\). Its coordinate is then negative because
\(L_0>K\), and \(H_-\le1=f_n\) there. To see the former inequality
on the entire negative half-line in this coordinate, use the
profile at \(v=0\), where it equals
\(1-t^{-3/4}p_t(0)<1\), its positive derivative near zero, and the
fixed gap of \(g\) below one away from zero. Thus comparison
propagates on \(x<0\) with the exact boundary value on \(x\ge0\).

For \(a>0\) let \(\eta_\pm=\kappa\ln t\pm[4A(1-t^{-1/4})+L_0]\).
Under the substitution \(v=(x+\eta_\pm)/\sqrt t\), the jump in
\(f_0(x)\) moves to \(\eta_\pm/\sqrt t\). Thus, integrating on
\(\mathbb R\),
\[
 \int(H_\pm(t,x)-f_0(x))\dd x
 =\sqrt t\int(g-f_0)\dd v+\eta_\pm+\int q\dd v
      \pm t^{-1/4}\int p_t\dd v .
\]
The terms after the Gaussian area sum to \(\kappa\ln t+O_W(1)\)
since \(\int |q|<\infty\) and \(\sup_t\int |p_t|<\infty\). The Gaussian
area is \((b-a)\sqrt{2/\pi}\) by the integration in the main
theorem. For \(a=0\) integrate over \(x<0\) only. The shift is
bounded and \(\int_{-\infty}^0 g(v)\dd v=b\sqrt{2/\pi}\).
Using \eqref{eq:area} proves \eqref{eq:boundedSeq}. The case
\(b=0\) follows from Proposition~\ref{prop:flat}.
\end{proof}

\section{A sliding window of linear length}\label{sec:window}

Suppose \(0\le a<b\) and take integers \(0\le w_n<n\). Write
\[
 E_n(r)=\frac{C_n(r)-nh}{\sqrt n},\quad
 L=\frac{b-a}{\sqrt{2\pi}},\quad
 r^{\rm sl}_j=\max(1,j-w_n),\qquad w_n/n\longrightarrow\alpha\in(0,1).
\]
The \emph{initial block} schedule \(r^{\rm bl}\) announces the first
\(w_n+1\) indices together before output one and each remaining
index immediately before its own output. Use \(U(t,x)=g(x/\sqrt t)\)
as in \eqref{eq:g}. When \(a=0\) take
\(U(t,x)=\min(1,2\Phi(x/(b\sqrt t)))\), including the cap at one.
For \(G\) standard normal put
\begin{align*}
 V_\alpha(x)&=\max_{a\le s\le b}\E U(1-\alpha,x+s\sqrt\alpha G),\\
 H_\alpha&=\int_{\mathbb R}(V_\alpha(x)-f_0(x))\dd x .
\end{align*}

\begin{theorem}\label{thm:window}
The initial block has limit \(E_n(r^{\rm bl})\to H_\alpha\).
For the sliding window,
\begin{equation}\label{eq:slide}
 L+J_\alpha\le\liminf_n E_n(r^{\rm sl})
 \le\limsup_n E_n(r^{\rm sl})\le H_\alpha\le 2L-\delta_\alpha ,
\end{equation}
where \(J_\alpha>0\) is given in \eqref{eq:gain} and
\[
 \delta_\alpha=
 \begin{cases}
 L(a/b)^3(1-\sqrt{1-\alpha})^2,&a>0,\\
 \displaystyle\frac{b\alpha^2}4
       \min\{3\phi(1)/16,\,\phi(1/2)\Phi(-2)\},&a=0 .
 \end{cases}
\]
The lower bound holds for any prescribed schedules with
\(\limsup_n\max_j(j-r_j)/n\le\alpha\).
\end{theorem}

\subsection{The cost of committing to an initial block}

Let \(m=w_n+1\). With starting surplus \(x\sqrt n\) the optimal
initial-block test has value
\[
 \max_{|w|=m}\E f_{n-m}(x\sqrt n+S_w),
\]
where \(S_w\) is the centered information sum of the fixed word
\(w\). The remaining sequential value
\(f_{n-m}(\sqrt n\,\cdot)\) converges uniformly to
\(U(1-\alpha,\cdot)\). Indeed Proposition~\ref{prop:seq} and
monotonicity give convergence at all points by continuity,
including zero. A finite grid and the limits zero and one at
infinity give uniform convergence. Along maximizing words the
subsequence argument of Proposition~\ref{prop:full} gives either
a drift to \(-\infty\) in probability or a limit
\(S_w/\sqrt n\Rightarrow s\sqrt\alpha G-d\) with
\(s\in[a,b]\) and \(d\ge0\). Removing \(d\) only increases the
limiting value. Conversely any \(s^2\in[a^2,b^2]\) is attainable
by mixing endpoint rows in deterministic proportions. Hence the
limit is \(V_\alpha(x)\), and \eqref{eq:dom}--\eqref{eq:integrate}
give \(H_\alpha\). A sliding-window sampler can ignore early
announcements after this first block, giving the upper comparison.

For \(a>0\) denote Gaussian convolution of standard deviation
\(s\) by \(P_s^{\rm G}\), and write \(u_\pm=\max(\pm u,0)\).
Differentiating \(P_{s\sqrt t}^{\rm G}U(1-t,\cdot)\) and using
\eqref{eq:pde} gives
\begin{align*}
 &U(1,x)-P_{s\sqrt\alpha}^{\rm G}U(1-\alpha,\cdot)(x)\\
 &\qquad=\frac12\int_0^\alpha P_{s\sqrt t}^{\rm G}
 \left[(b^2-s^2)(U_{xx})_+ +(s^2-a^2)(U_{xx})_-\right](x)\dd t ,
\end{align*}
with derivatives at time \(1-t\). They are bounded and continuous
across zero because \(1-t\ge1-\alpha>0\) and the second derivatives
match. On their respective half-lines both curvatures dominate
\[
 k_t(y)=\frac{2|y|\phi(y/(a\sqrt{1-t}))}{(a+b)b^2(1-t)^{3/2}} .
\]
The kernel dominates \(a/b\) times the kernel with standard
deviation \(a\sqrt t\). Write
\(M_\pm=P_{a\sqrt t}^{\rm G}(k_t\ind_{\{\pm y>0\}})\).
Before maximizing over \(s\) we thus have a common lower bound
\((b^2-a^2)(a/b)\min(M_+,M_-)\) on the integrand.
By symmetry and decrease of the Gaussian kernel with distance,
\(M_-\) is smaller for \(x\ge0\), and conversely for \(x\le0\).
Hence
\begin{align*}
 \int_{\mathbb R}\min(M_+,M_-)\dd x
 &=2\int_0^\infty k_t(y)\Phi(-y/(a\sqrt t))\dd y\\
 &=\frac{2a^2\phi(0)}{(a+b)b^2}\big((1-t)^{-1/2}-1\big).
\end{align*}
The second equality follows by parts from
\(\int_0^\infty u\phi(u)\Phi(-cu)\dd u
 =\phi(0)(1-c/\sqrt{1+c^2})/2\).
Integrating in \(t\) gives \(2L-H_\alpha\ge\delta_\alpha\).

For \(a=0\) the capped profile has a derivative jump at zero.
For \(x<0\) convolution of the smooth extension gives
\[
 2\Phi\left(x/\sqrt{(1-\alpha)b^2+\alpha s^2}\right)
 \le U(1,x).
\]
For \(x\ge0\) use the cap. Set \(d=-x/b\) and restrict to
\(\sqrt\alpha/4\le d\le\sqrt\alpha/2\). If \(s\le b/2\), the
extension alone loses at least
\(2\int_d^{d/\sqrt{1-3\alpha/4}}\phi(u)\dd u
 \ge3\phi(1)\alpha^{3/2}/16\), since the upper endpoint is at
most one. If \(s\ge b/2\), on \(G\ge2\) the surplus is at least
\(b\sqrt\alpha/2\), so the cap costs at least
\(2\Phi(\sqrt\alpha/2)-1\ge\sqrt\alpha\phi(1/2)\) on this event.
Taking the smaller bound and integrating over the stated interval
in \(x\) proves the second formula for \(\delta_\alpha\).

\subsection{Decisions based on an observed prefix}

Put \(\Delta=b^2-a^2\), \(h_\alpha=\min(1-\alpha,1/2)\).
For \((\lambda,d)=(b,-\Delta),(a,\Delta)\), omitting the pair
with \(\lambda=0\), define
\[
 l(s)=\lambda^2(1-s)+\min(0,d)s,\qquad
 u(s)=\lambda^2(1-s)+\max(0,d)s .
\]
The gain used in \eqref{eq:slide} is
\begin{equation}\label{eq:gain}
 J_\alpha=\sum_{(\lambda,d)}
  \int_0^{h_\alpha}\frac{\Delta l(s)}{4\sqrt{2\pi}\,u(s)^{3/2}}
  \left(1-\sqrt{\frac{l(s)}{l(s)+\lambda^2s}}\right)\dd s .
\end{equation}
At \(l=0\) use continuity. The term with \(\lambda=b\) is strictly
positive in the interior.

Fix \(0<c<h_\alpha\) and divide the final fraction \(c\) into
\(m\) equal blocks of length fraction \(\eta=c/m\), rounding
boundaries down. For a positive threshold \(z\sqrt n\) take
\(\lambda=b\) as baseline, and for a negative one take \(\lambda=a\).
When \(\lambda=0\) keep the zero step, which meets every negative
threshold with certainty. In the following construction take
\(\lambda>0\). For each fixed threshold and \(s=i\eta\), \(0\le i<m\),
use only the observed prefix through output \(\lfloor sn\rfloor\).
Normalize its sum by \(\sqrt n\), writing
\[
 X_s=\frac{1}{\sqrt n}\sum_{j=1}^{\lfloor sn\rfloor}
       (-\log_2 W_{i_j}(Y_j)-h).
\]
For the block starting just after \(\lfloor(1-c+s)n\rfloor\), switch from \(b\) to \(a\) if
\(X_s>z>0\), or from \(a\) to \(b\) if \(X_s<z<0\).
Otherwise use the baseline. For each position \(j\) of this block,
\[
 r_j-\lfloor sn\rfloor\ge j-w_n-\lfloor sn\rfloor
 > (1-c)n-w_n>0
\]
for large \(n\), where \(w_n\) can be any maximum lookahead with
\(\limsup w_n/n\le\alpha\). The prefix is therefore available at
every required announcement, even when indices arrive out of order.
Since \(c<1/2\), all observations are of baseline outputs.

With \(c,m\) fixed and \(\lambda>0\), the joint central limit theorem
for independent blocks gives the corresponding Gaussian test as \(n\to\infty\).
One can prepare independent copies for each possible block choice.
The decision boundaries have probability zero for \(s>0\) and
\(z\ne0\) avoids a tie at \(s=0\). An independent baseline segment
of length fraction \(1-2c>0\) gives a continuous final sum.
The second moment bound in \eqref{eq:dom} also applies to these
centered tests on both half-lines. We may therefore integrate their
limiting probabilities. The baseline alone gives \(L\).

In the Gaussian test enable the decisions in increasing order
of \(i\), leaving all later blocks at baseline. Conditional on the
observations through \(s\), earlier choices are fixed. If a length
fraction \(q\in[0,s]\) has switched, the unobserved sum has
variance \(v_0=\lambda^2(1-s)+dq\). This includes all announced
but unobserved positions. On a switch the new variance is
\(v_1=v_0+d\eta\). Put \(y=|X_s-z|\). For either sign of \(z\)
the conditional improvement is
\[
 \int_{\min(v_0,v_1)}^{\max(v_0,v_1)}
 \frac{y e^{-y^2/(2v)}}{2\sqrt{2\pi}\,v^{3/2}}\dd v
 \ \ge\ \frac{\Delta\eta\,y e^{-y^2/(2l_\eta)}}{
                 2\sqrt{2\pi}\,u_\eta^{3/2}},
\]
where \(l_\eta,u_\eta\) replace the final \(s\) multiplying
\(\min(0,d),\max(0,d)\) by \(s+\eta\). This is a pathwise bound,
so no independence between \(q\) and \(X_s\) is needed.

For \(s>0\), integrating over the triggered thresholds and averaging over
\(X_s\sim N(0,\lambda^2s)\) supplies the factor
\(\Phi(-y/(\lambda\sqrt s))\) for \(y>0\). Indeed on the positive
side \(0<z<X_s\) means \(0<y<X_s\), and the other side is
symmetric. Integration by parts gives, for \(l,p>0\),
\[
 \int_0^\infty y e^{-y^2/(2l)}\Phi(-y/p)\dd y
       =\frac l2\left(1-\sqrt{\frac l{l+p^2}}\right).
\]
The first decision at \(s=0\) has zero gain. Summing, then taking
\(m\to\infty\) for fixed \(c\), gives the integrals in
\eqref{eq:gain} up to \(c\) by Riemann sums. Let \(c\uparrow h_\alpha\).
This completes the proof of Theorem~\ref{thm:window}.

\begin{remark}
The maximum lookahead alone cannot give the strict upper bound.
Advance only the last index by \(w_n\). Fixing it gives the
sequential cost for \(n-1\) positions as a lower bound, and storing
it gives the sequential cost for \(n\) as an upper bound. The
normalized excess still tends to \(2L\).
\end{remark}

\section{Finite calculations and boundary examples}\label{sec:examples}

The following four rows use powers of two as their positive
probabilities. In each example \(h=4\). Each pair in the last column
lists the two equally likely increment values, allowing repetition.
\begin{center}
\begin{tabular}{clc}
\toprule
Row & Cell counts and probabilities & \(X_i\)\\
\midrule
\(A\) & \(4\) at \(1/8\), \(16\) at \(1/32\) & \((-1,1)\)\\
\(B\) & \(2\) at \(1/4\), \(32\) at \(1/64\) & \((-2,2)\)\\
\(U\) & \(16\) at \(1/16\) & \((0,0)\)\\
\(D\) & \(1\) at \(1/2\), \(32\) at \(1/64\) & \((-3,2)\)\\
\bottomrule
\end{tabular}
\end{center}
Zero padding gives a common output alphabet. Every leaf of positive
mass has an integral information value. Hence the integer-ratio
condition of Lemma~\ref{lem:finite} holds.

\subsection{Two positive standard deviations}
For the pair \(A,B\), let \(p_n(t)\) be the optimal probability of
\(S_n\ge t\) for an integer threshold \(t\). Then
\begin{equation}\label{eq:excess}
 C_n-4n=-2n+\sum_{t=-2n+1}^{2n}p_n(t).
\end{equation}
Sequentially, \(p_0(t)=\ind_{\{t\le0\}}\) and
\[
 2p_{n+1}(t)=
 \max_{d\in\{1,2\}}\big(p_n(t-d)+p_n(t+d)\big).
\]
With full preview a word containing \(r\) requests for \(B\)
gives mass \(2^{-n}[s^j]P_r(s)\) at \(S_n=2j-n-r\), where
\[
 P_r(s)=(1+s)^{n-r}(1+s^2)^r .
\]
Sum the coefficients at or above each threshold and maximize over
\(0\le r\le n\). For example, the coefficients can be obtained
by matching powers in
\[
 (1+s)(1+s^2)P'_r(s)=\big(n-r+2rs+(n+r)s^2\big)P_r(s),
 \qquad P_r(0)=1 .
\]
Table~\ref{tab:ab} gives the resulting exact finite values rounded
after scaling. The excess is positive even though every test has
mean path information exactly \(4n\).

\begin{table}[ht]
\caption{Excess entropy divided by \(\sqrt n\) for rows \(A,B\).}
\label{tab:ab}
\centering
\begin{tabular}{rrr}
\toprule
\(n\)&Sequential&Full preview\\
\midrule
4    &0.593750&0.562500\\
16   &0.685070&0.517918\\
64   &0.738483&0.467726\\
256  &0.767413&0.435668\\
1024 &0.782454&0.417889\\
\midrule
Limit&0.797885&0.398942\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Coincident endpoints}
Pair \(U\) with \(D\). Only \(U\) has maximum entropy, so \(a=b=0\).
For three draws consider the thresholds from one to six.
With denominator eight, the optimal tail probabilities have numerators
\[
 (5,4,2,2,1,1)\quad\text{sequentially},\qquad
 (4,4,2,2,1,1)\quad\text{with full preview}.
\]
Indeed the sequential test can play \(D\)
until it reaches the threshold and freeze with \(U\). Any other test
uses an initial segment of the same list of independent \(D\)
increments, so cannot do better. Full preview chooses a fixed
number of increments from zero to three. Summing gives respective
excesses \(15/8\) and \(7/4\) bits. Replacing \(U\) by \(A\)
gives \(a=b=1\) and the same two methods of tail calculation as
in \eqref{eq:excess}, with support extended down to \(-3n\) and
each row's own increments. The excesses at \(n=3\) are \(7/8\)
and \(3/4\). Thus a row whose entropy is only \(7/2\) bits can
produce a finite timing difference in either case.

\subsection{Two different constant terms}\label{sec:walk}
For rows \(A,U\) let \(S_r\) be a simple symmetric walk started
at zero and \(M_n=\max_{0\le r\le n}S_r\).
The sequential test for a positive integer threshold \(t\) plays
\(A\) until it reaches \(t\), then freezes with \(U\).
Every test uses a prefix of the same list of independent walk
steps, so its success probability is at most \(\Pr(M_n\ge t)\).
Reflecting the path after the first visit to \(t\) pairs paths
ending strictly below \(t\) after a visit with those ending above
\(t\). Thus \(\Pr(M_n\ge t)=\Pr(S_n\ge t)+\Pr(S_n>t)\).

Full preview chooses the number \(r\) of walk steps. Write
\(T_r(t)=\Pr(S_r\ge t)\) and \(p_r(t)=\Pr(S_r=t)\).
For \(t\ge1\), symmetry and unimodality on the parity lattice give
\[
 4(T_{r+2}(t)-T_r(t))
 =p_r(t-2)+p_r(t-1)-p_r(t)-p_r(t+1)\ge0.
\]
Thus it suffices to compare \(n\) with \(n-1\).
The gain of \(n-1\) over \(n\) is
\((p_{n-1}(t)-p_{n-1}(t-1))/2\), positive only on the parity
of \(n-1\). Nonpositive thresholds can be met with certainty.
Summing the positive integer tails and using Lemma~\ref{lem:finite}
gives the exact identities
\begin{align*}
 C_n^{\pv}-4n&=\E S_n^++\tfrac12\Pr(S_{n-1}>0)
       =\sqrt{n/(2\pi)}+\tfrac14+O(n^{-1/2}),\\
 C_n^{\on}-4n&=2\E S_n^+-\Pr(S_n>0)
       =\sqrt{2n/\pi}-\tfrac12+O(n^{-1/2}).
\end{align*}
Indeed \(\E S_n^+=n2^{-n}\binom{n-1}{\lfloor(n-1)/2\rfloor}\)
by conditioning one step in \(\E S_n\ind_{\{S_n>0\}}\) and
using exchangeability. The estimates follow from Stirling's
formula. In particular the general bounded remainder in
\eqref{eq:boundedFull} cannot be replaced by \(o(1)\).

\subsection{What equal variances can conceal}
We specify additional rows by pairs (information in bits, number
of cells). A cell with information \(j\) has mass \(2^{-j}\). The following rows have mean information \(h\).
\begin{center}
\begin{tabular}{cclcc}
\toprule
Row & \(h\) & Pairs & \(s_i^2\) & \(m_i\)\\
\midrule
\(P\) & 5 & \((4,8),(6,32)\) & 1 & 0\\
\(Q\) & 5 & \((3,1),(5,24),(7,16)\) & 1 & 0\\
\(R\) & 4 & \((2,1),(4,4),(5,16)\) & \(3/2\) & \(-3/2\)\\
\(S\) & 4 & \((3,4),(4,4),(6,16)\) & \(3/2\) & \(3/2\)\\
\bottomrule
\end{tabular}
\end{center}
For \(P,Q\) the excess is bounded under every schedule, yet it
is at least half a bit even with full preview. Let \(p(t)\) denote
the mass at \(t\) of the centered sum of \(n-1\) copies of \(P\).
For \(t\equiv n-1\pmod 2\), replacing the last \(P\) in \(P^n\)
by \(Q\) increases the inclusive tail by
\((3p(t)+p(t-2))/8\), directly from the two increment laws.
These gains sum to \(1/2\), and all other thresholds may keep \(P^n\).

For \(R,S\) the third moments differ, so the sequential excess
grows logarithmically. In fact
\(\kappa=2\phi(1)/3\). Adding \(B\) gives
\(a=\sqrt{3/2},\ b=2,\ \Delta_a=3,\ \Delta_b=0\).
The following values use the exact integer recursion
\eqref{eq:bell}, rounding only at display. Write
\(e_n=C_n^{\on}-4n\) and \(\mathcal R_n=e_n-(b-a)\sqrt{2n/\pi}-\kappa\ln n\).
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Rows & \(\kappa\) & \(e_{512}\) & \(e_{1024}\) & \(\mathcal R_{1024}\)\\
\midrule
\(R,S\)   & 0.16131382 & 1.523032 & 1.634858 & 0.516715\\
\(R,S,B\) & 0.10004749 & 15.110926 & 20.978736 & 0.491209\\
\bottomrule
\end{tabular}
\end{center}
Boundedness of \(\mathcal R_n\) alone does not imply its convergence.

\subsection{Four schedules at one horizon}
For \(n=8,\ w_n=4\), keeping already announced indices in a queue
in the tail recursion gives these exact excesses in bits.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Rows & Full & Sliding & Initial block & Sequential\\
\midrule
\(A,B\) & \(395/256\) & \(433/256\) & \(441/256\) & \(467/256\)\\
\(U,B\) & \(344/128\) & \(379/128\) & \(410/128\) & \(467/128\)\\
\bottomrule
\end{tabular}
\end{center}
At \(n=4,\ w_n=2\) the first three values for \(A,B\) coincide.
Strictness in Theorem~\ref{thm:window} is asymptotic.
For \(A,B\) at \(\alpha=1/2\), numerical integration of
\eqref{eq:gain} gives \(L+J_\alpha\approx0.41593430\), while
\(2L-\delta_\alpha\approx0.79360658\). The bounds in
\eqref{eq:slide} use the analytic expressions.

\section{An application to winning every round}\label{sec:game}

We now construct a game in which maximizing a worst-case probability
forces the product laws above. Fix a rational table and a common
denominator \(D\). For a given row write its positive probabilities
as \(m_i/D\) for positive integers \(m_i\) summing to \(D\).
Here \(i\) indexes cells within that row. The row for time \(t\)
is announced at \(r_t\), according to the given schedule. Replace each
cell by \(R_t=DL_t\) actions in group \(i\), where \(L_t\ge2\) is
a predetermined integer. An input specifies the entire row word and
one hidden forbidden set per round. Neither the forbidden sets nor
any win or loss information is revealed during play. A win requires
avoiding every forbidden set.

A basic forbidden set takes \(D\) actions from each group. Also
allow, for any two distinct groups \(i,j\), a change of the two
counts by \(\pm(m_j,-m_i)\). Both signs are available and all subsets
with the stated counts are allowed. These counts lie between zero
and \(2D\le R_t\).

\begin{proposition}\label{prop:game}
The optimal worst-case win probability and its seed cost satisfy
\[
 V_n=\prod_{t=1}^n(1-1/L_t),\qquad
 \left|C_n^{\mathrm{game}}(r)-C_n(r)-\sum_{t=1}^n\log_2 R_t\right|
 \le\log_2 e .
\]
Here \(C_n(r)\) is the cost of the original table, and
\(C_n^{\mathrm{game}}(r)\) is the least seed entropy attaining \(V_n\).
Thus the main theorem gives both game expansions after addition of
the displayed sum of logarithms.
\end{proposition}

\begin{proof}
At a fixed time write \(R=R_t\) and \(L=L_t\). Assign mass
\(m_i/(DR)\) to each action in group \(i\). Every forbidden set
then has mass \(1/L\), since the changes cancel. Conversely choose
a distribution with positive weight on the basic pattern and on
every signed pair pattern, with equal weights for opposite signs.
Choose the subsets uniformly within groups. Each action has
probability \(D/R=1/L\) of being forbidden. Against independent
such choices over time, any action word wins with probability equal
to the stated product. This proves the upper bound. Independent
use of the specified action probabilities attains it.

Let \(B_t\) be the matrix with one row per forbidden set and one
column per action, containing a one precisely when the action is
allowed. In one round any optimal action distribution must give
the same success on every row, since the averaging distribution
has full support. Exchanging two actions of a group in a basic
set shows that each action in group \(i\) has a common mass \(u_i\),
as \(0<D<R\). The pair changes then give \(m_j u_i=m_i u_j\).
Normalization forces \(u_i=m_i/(DR)\), including the single-group
case. This strictly positive solution implies full column rank.
Indeed if \(B_t z=0\), averaging over forbidden sets gives
\((1-1/L)\sum_j z_j=0\). A nonzero \(z\) would allow a sufficiently
small perturbation of the solution preserving positivity, total
mass and success probabilities, contradicting uniqueness.

Fix a row word. With no feedback, the action word distribution
is independent of the hidden choices. Its success matrix is
\(\bigotimes_t B_t\), of full column rank by taking tensor products
of left inverses. Averaging with full support forces equality on
every row of this matrix as well. Hence the product action law is
the unique optimal distribution for this word. This holds for every
word, which is precisely the exact sampling requirement for the
expanded rows.

Each leaf information value increases by
\(c=\sum_t\log_2 R_t\). A test can also see the copy labels.
Under the forced law these can be sampled as independent uniform
labels at the respective times, conditionally on each chosen cell.
Presampling the labels represents any such test as a mixture of
tests on the original cells. Its hit probability is bounded by
the best deterministic test at the shifted threshold, and ignoring
labels attains that bound. Hence the tail integral increases by
exactly \(c\). Applying Lemma~\ref{lem:finite} to both trees shows
that the entropy shift differs from \(c\) by at most \(\log_2 e\),
which suffices for the expansions.
\end{proof}

Taking \(L_t=n+t\) makes the probability telescope to \(1/2\).
The number of actions then grows with \(n\). Taking \(L_t=2\)
keeps a fixed action alphabet per row and gives probability \(2^{-n}\).
The argument uses exact attainment and the absence of feedback about
the forbidden sets.

\begin{example}
Take \((m_1,m_2)=(1,2)\), \(D=3\), \(L=2\). The twelve actions
fall into two groups of six. The possible forbidden counts are
\((3,3)\), \((5,2)\), and \((1,4)\), giving
\(\binom63^2+2\binom65\binom62=580\) rows and column rank twelve.
If one keeps only \((3,3)\), any mixture of the two uniform group
laws succeeds with probability one half. In this case column rank
drops to eleven. Indeed swapping actions shows that any vector in
the kernel is constant within each group, and the two constants
must sum to zero.
\end{example}

\subsection*{Use of AI tools}
OpenAI Codex was used extensively in developing the mathematical
arguments, drafting and revising the text, and writing the accompanying
verification scripts in \texttt{anc/checks/} (Python standard library only).
Versions~1.0 and~2.0 were previously archived on GitHub
(\href{https://github.com/nfz/math/tree/cb4f231/papers/exact-sampling-input-preview}{nfz/math};
repository concept DOI
\href{https://doi.org/10.5281/zenodo.25680005}{10.5281/zenodo.25680005}).
No formal proof assistant was used, and no independent human peer review
is claimed.

\end{document}